\PassOptionsToPackage{unicode}{hyperref}
\PassOptionsToPackage{hyphens}{url}
\documentclass[
  11pt,
]{article}
\usepackage{amsmath,amssymb}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage[utf8]{inputenc}
  \usepackage{textcomp} 
\else 
  \usepackage{unicode-math} 
  \defaultfontfeatures{Scale=MatchLowercase}
  \defaultfontfeatures[\rmfamily]{Ligatures=TeX,Scale=1}
\fi
\usepackage{lmodern}
\ifPDFTeX\else
\fi
\IfFileExists{upquote.sty}{\usepackage{upquote}}{}
\IfFileExists{microtype.sty}{
  \usepackage[]{microtype}
  \UseMicrotypeSet[protrusion]{basicmath} 
}{}
\makeatletter
\@ifundefined{KOMAClassName}{
  \IfFileExists{parskip.sty}{%
    \usepackage{parskip}
  }{
    \setlength{\parindent}{0pt}
    \setlength{\parskip}{6pt plus 2pt minus 1pt}}
}{
  \KOMAoptions{parskip=half}}
\makeatother
\usepackage{xcolor}
\usepackage[margin=0.91in]{geometry}
\providecommand{\tightlist}{%
  \setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\usepackage{amsmath,amssymb}
\ifLuaTeX
  \usepackage{selnolig}  
\fi
\usepackage{bookmark}
\IfFileExists{xurl.sty}{\usepackage{xurl}}{} 
\hypersetup{
  pdftitle={Irrational class-number growth and a natural boundary in number-field towers},
  pdfauthor={requirebuzz},
  hidelinks,
  pdfcreator={LaTeX via pandoc}}

\title{Irrational class-number growth and a natural boundary in
number-field towers}
\author{requirebuzz}
\date{}

\begin{document}
\maketitle

\section{Main results}\label{main-results}

Let \(p\) be odd, \(d\ge8\), and \(R=p^\ell\ge d\). For each
\(Q=p^b\ge22\) there exists a totally imaginary number field \(L\) of
degree \(4pR\) and a \(\Gamma=\mathbf Z_p^d\)-extension \(K/L\) which is
totally ramified at the unique prime above \(p\) and unramified at all
other finite primes. All ordinary \(p\)-class groups in the tower are
elementary abelian and the base group has order \(p\). Put
\(e_n=v_p(h(K^{p^n\Gamma}))\). Then, for \(q=p^r\), \(r\ge0\), \[
 e_{b+r}=Q^4(748q^3+2S(q)),\qquad S(q)=\sum_{j\in\mathbf Z}(3q^2-j^2-2)_+ .
\] Consequently the leading coefficient is the irrational number
\(\lambda=Q(748+8\sqrt3)\) in \(e_n=\lambda p^{3n}+O(p^n)\). The
generating function extends meromorphically to \(|z|<p^{-1}\) with just
a simple pole at \(p^{-3}\). Its boundary is natural, and after
subtracting the leading term it is a strong natural boundary. This
answers negatively Monsky's rationality question (p.~509) and disproves
Conjecture 1.1 in Wan's formulation over number fields. This does not
assert irrationality of the usual \(\mu\)-invariant, nor does it concern
pseudo-nullity conjectures for other towers. For example
\(p=3,d=8,R=9,Q=27\) gives base degree 108 and \(e_3=398580750\).

\section{Arithmetic realization}\label{arithmetic-realization}

Write \(k=\mathbf F_p\) and \(S=k[[x_1,\dots,x_d]]\), where
\(x_i=(\gamma_i-\gamma_i^{-1})/2\) in the completed group ring. Let
\(f\) consist of \(a\) even and \(t\) odd series under simultaneous
negation, all with zero constant term, where \(0\le a<t\le R\). For any
\(N\) the same base degree and ramification conditions are possible with
ordinary class groups \[
 A(K^U)=S/(g,I_U),\quad I_U=(u-1:u\in U),\qquad g\equiv f\bmod\mathfrak m^N .
\] Norm is projection; extension is lift followed by relative group sum.

\textbf{Auxiliary fields.} Take \(m=1\) if \(p\equiv3\bmod4\), otherwise
the least positive quadratic nonresidue. In the latter case it is prime
and at most \(\sqrt p\): otherwise divide \(p=am+b\) with \(0<a,b<m\)
and use that \(-1,a,b\) are residues and \(m\) is not. Set
\(E=\mathbf Q(\sqrt{-m},\sqrt{2p})\) and \(F=EQ_\ell\), with \(Q_\ell\)
the degree \(R\) cyclotomic layer. Let \(c,\sigma\) negate the first,
respectively second radical. There is one prime over \(p\), with local
degree four in \(E\), totally ramified in \(F/E\). None of the three
quadratic fields is the quadratic subfield of \(\mathbf Q(\mu_p)\), so
\(F\) is disjoint from that cyclotomic field.

Here \(A(E)=0\). For the first imaginary quadratic field the Minkowski
bound \(B\le4\sqrt m/3\) gives
\(h\le\sum_{i\le B}\lfloor B/i\rfloor\le B^2<p\) (or use
\(h(\mathbf Q(i))=1\)). For the real field \(B=\sqrt{2p}\) gives
\(B(1+\log B)<p\) for \(p\ge17\); for \(p=3,5,7,11,13\) the
divisor-count upper bounds are \(3,5,5,8,10\) and can each be reduced by
one because 2 ramifies. For the third field \(\mathbf Q(\sqrt{-d_0})\),
\(d_0\) is the square-free part of \(2pm\), and \(D_0=4d_0\le8p^{3/2}\).
The prime over 2 gives a nontrivial class of order two since
\(x^2+d_0y^2=2\) has no integral solution. The odd-character cotangent
formula, bounded by the odd harmonic sum, gives
\(L(1,\chi)\le1+\frac12\log(D_0/2)\). Thus \[
 h/p\le(\sqrt8/\pi)p^{-1/4}(1+\log2+\tfrac34\log p)<2,
\] by maximizing over \(\log p\). As \(h\) is even, \(p\nmid h\).
Invariants for the involutions are the extensions of the corresponding
quadratic class groups, by norm and the prime-to-\(p\) degrees, so all
four character components vanish.

In a finite Galois \(p\)-extension with precisely one ramified prime,
totally ramified, norm identifies class-group coinvariants with the
lower class group. Indeed, in the upper Hilbert \(p\)-class field the
inertia group maps isomorphically to the relative Galois group;
quotienting the resulting semidirect product by its normal closure
leaves the coinvariants and cuts out exactly the lower Hilbert
\(p\)-class field. Descending from the upper to a finite layer will
always use this fact. In particular \(A(F)=0\) by Nakayama.

Use the torsion-free quotient of the \((-,-)\) component of the maximal
abelian pro-\(p\) extension of \(F\) unramified outside \(p\). Its group
\(\Pi\) is \(\mathbf Z_p^R\): the local principal units rationalized are
\(R\) regular representations of the four-group by the local logarithm
and normal basis, and global units have zero \(c\)-minus component by
the CM unit property and \(\mu_p\not\subset F\). The class-field unit
sequence gives the assertion, including total inertia since \(A(F)=0\).
The involutions lift together by Schur--Zassenhaus and compactness; both
invert \(\Pi\). Write \(F_n\) for standard layers and
\(G_n=\Pi/p^n\Pi\). All their \(p\)-class groups vanish by coinvariants
and Nakayama.

Their completed \(p\)-unit groups \(P_n\) have norm-compatible
\(\mathbf Z_p[G_n]\)-bases \(e_i^+,e_i^-\), \(1\le i\le R\), fixed by
\(c\) and of indicated sign under \(\sigma\). Only \(e_1^+\) has
valuation 1; the rest have valuation zero. At the bottom use Dirichlet's
ranks \(2R\) and \(R\) for the full and \(\sigma\)-invariant \(p\)-unit
groups, and surjectivity of valuation (the class group has no
\(p\)-part). For successive cyclic \(p\)-steps, the away-from-\(p\)
ideal invariants are precisely extended ideals and the \(p\)-class
groups are zero. Hilbert 90 and the ideal sequence give \(H^1(P)=0\).
The \(p\)-unit character is a multiple of the regular character (complex
places have free orbits; the unique \(p\)-place cancels the augmentation
term), hence the Herbrand quotient is one, so norm is surjective. Lift
and apply sign idempotents. Modulo \(p\) a kernel of the map from the
free group ring would contain invariants, whose images are extensions of
the bottom basis. This extension is injective: a \(p\)-th root in the
upper field is unique since it contains no \(\mu_p\), hence descends.
Dimension equality gives the claimed basis over the completed integral
ring as well.

\textbf{Prescribing rows.} For \(\rho\in\{c,\sigma\}\), a prime inert
over \(F^\rho\) splits in every vertical layer: the Frobenius over
\(F^\rho\) has form \(\gamma\rho\) and squares to one. The induced
affine inversion on primes has one fixed point over that prime,
compatible through the layers. A residue character \(\chi\) to \(k\)
there gives the group-ring row on \(p\)-units with coefficient at
\(\gamma\) equal to \(\chi(\gamma^{-1}z)\). On changing layers sums over
a fiber are precisely norm characters. At any fixed finite layer \(j\)
every \(\rho\)-equivariant row is obtainable. To see this, let \(\eta\)
be its invariant identity coefficient and \(D=F_j(\mu_p)\). The
\(p\)-unit space injects into \(D^\times/D^{\times p}\) by the valuation
criterion and the prime-to-\(p\) degree. One can adjoin an independent
element \(\alpha\in F^\rho\) whose valuation at a previously selected
away-from-\(p\) prime is prime to \(p\), and specify \(\eta(\alpha)\),
as that valuation is preserved in the vertical extension. In the
resulting Kummer extension over \(D\), take the involution lifting
\(\rho\) on \(F_j\) and acting trivially on \(\mu_p\); such an
involution is the \(p\)-th power of any lift. It commutes with \(\eta\),
and its product with \(\eta/2\) squares to \(\eta\). Chebotarev applied
over \(F^\rho\) realizes that product as Frobenius at a chosen prime
upstairs, with a lower prime of absolute residue degree one (higher
degrees have Dirichlet density zero). The relative residue degree to
\(D\) is two, and the residue field of the lower prime has size
\(1\bmod p\). The power residue character upstairs is therefore the
specified \(\eta\). We may exclude finitely many primes.

\textbf{Rows and horizontal extension.} Set \(u=R-t,\ v=t-a\), use
\(p^j\ge N\), and designate \(u+v\) positive and \(u\) negative columns
for elimination. Here \(E_i^\pm\) are coordinate rows. For
\(1\le i\le u\) take a \(c\)-inert prime with row \(E_{v+i}^++E_i^-\),
and its \(\sigma\)-conjugate with conjugated character, giving
\(E_{v+i}^+-E_i^-\). The primes differ because absolute degree one below
them implies splitting in \(F^c/Q_\ell\). Then take \(v\)
\(\sigma\)-inert primes with rows \(E_i^+\) for \(2\le i\le v\), and
first row \(E_1^+-\sum_{i=2}^vE_i^+-2\sum_{i=1}^uE_{v+i}^+\). In
\(F^\sigma\) choose an element \(\alpha\) generating a prime-to-\(p\)
power of this first prime, possible by \(A(F^\sigma)=0\). Take a final
\(\sigma\)-inert prime with the row \(f\) in remaining columns, zero in
eliminated columns, and with \(\chi_*(\alpha)=1\). The parity
prescription makes this row equivariant. The first rows have an
invertible pivot minor by augmentation, and eliminate to one row
\(g\equiv f\bmod\mathfrak m^N\). This construction takes place over
\(k[[\Pi]]\) before projection to the desired \(d\) coordinates.

The sum of all the bottom characters is the valuation on \(p\)-units; in
particular it kills ordinary units. The ray-class sequence defines a
cyclic degree-\(p\) extension \(L/F\) totally ramified at the chosen
primes and unramified elsewhere. At \(p\) it is inert: applying
reciprocity to a generator of a prime-to-\(p\) power of the \(p\)-prime
gives nonzero Frobenius. This preserves the unique totally ramified
vertical prime after making the compositum. Set \(L_n=LF_n\) and
\(\Delta=\operatorname{Gal}(L/F)\). If \(B_n\) is the row matrix
projected to layer \(n\), \(Z_n=k[G_n]^{2u+v+1}\), and \(\epsilon\) is
the sum of augmentations, the ray-class sequence gives \[
 A(L_n)_\Delta=\ker\epsilon/B_n(U_n/p)
 =Z_n/B_n(P_n/p)=k[G_n]/(g),
\] with \(U_n\) the ordinary units. The first equality uses the largest
subextension of the Hilbert \(p\)-class field abelian over \(F_n\),
since the commutator with a lift of the cyclic horizontal generator
imposes the coinvariants. The local condition is exactly that inertia
factors through the chosen residue character: the horizontal extension
already realizes its order-\(p\) inertia and the Hilbert extension is
unramified upstairs. The second equality uses \(\epsilon B_n\) equal to
valuation; the last uses the pivot elimination.

The final character alone kills all bottom \(p\)-units, so defines an
auxiliary cyclic extension \(L_*/F\) ramified only at the last prime.
Then \(LL_*/L\) is unramified (the two local unit characters at that
prime agree). Reciprocity and \(\chi_*(\alpha)=1\) show that the first
\(\sigma\)-inert prime has nonzero Frobenius in \(L_*/F\). Its prime
above in \(L\), of relative residue degree one, generates the
one-dimensional bottom coinvariants and hence the class group as a
\(\Delta\)-module by Nakayama. That class is \(\Delta\)-fixed. At every
vertical layer the primes above it generate the group as a
\(G_n\)-module by norm, coinvariants and Nakayama, and each is again
horizontally fixed by total ramification. Thus the displayed quotient is
the ordinary class group itself. Norms sum the residue coordinates in
fibers and commute with the single pivot elimination. Descent to
arbitrary \(U\) uses vertical coinvariants. The extension formula
follows by norm surjectivity and extension after norm equal to the
relative group sum.

\textbf{Finite determinacy.} If, for \(s'\) rows,
\(\mathfrak m^hS^{s'}\subset J_fS^d+(f)S^{s'}\), take \(N\ge2h+1\). An
error \(e\in\mathfrak m^NS^{s'}\) can be written \(J_fu+Vf\) with
\(u,V\) of order at least \(N-h\). Substitute \(x-u\) and multiply by
\(1-V\): the resulting error has order at least
\(\min(2N-2h,2N-h-1)>N\), by expanding monomials (no characteristic-zero
denominators). Iterate to convergence of the coordinate changes and
invertible row operations. A full-rank Jacobian on the punctured
spectrum ensures such an \(h\). Frobenius powers \(\mathfrak m^{[p^n]}\)
are invariant under coordinate automorphisms and equal
\(I_{p^n\Gamma}\), so every standard-layer length transfers exactly. The
coordinate change need not be a group-ring coordinate change, and for
arbitrary \(U\) the quotient is asserted using \(g\), not \(f\).

\section{The geometric input}\label{the-geometric-input}

In \(\mathbf P^2_x\times\mathbf P^2_y\), impose \(\sum x_i y_i=0\) and
the following \((2,2)\)-form. For \(p\ge5\) use
\(UV-c_0\sum x_i^2y_i^2\), \(U=\sum x_i^2,V=\sum y_i^2\), \(c_0=4\) for
\(p=5\) and \(1\) otherwise. On \(x^\perp\) the form is nonzero: for
full support its vanishing would force all \(U-c_0x_i^2=0\) by looking
at a mixed term after elimination, giving \(c_0=3\); for support two it
forces \(U=0\) on the free coordinate yet takes value
\(-2c_0x_i^2x_j^2\) at the orthogonal vector with reversed coordinates;
support one is immediate. By symmetry both projections are finite. At a
singularity stationarity implies \(Vx_i^2=Uy_i^2\). If \(UV=0\), both
vanish; with zero multiplier the two supports must be disjoint and each
of size at least two, and with nonzero multiplier all nonzero \(x_iy_i\)
are equal, contradicting their zero sum. Otherwise normalize \(U=V=1\)
and \(y_i=\varepsilon_i x_i\), \(\varepsilon_i=\pm1\) on a support of
size \(l\). Stationarity and orthogonality give
\(c_0=l-(\sum\varepsilon_i)^2/l\in\{0,2,8/3\}\), excluded.

For \(p=3\) put \(X=x_1^2,Y=x_2^2,Z=x_3^2\) and use the diagonal form in
\(y\) with coefficients \(X+Y+Z\), \(X-Y+Z\), and \(X-Y-Z\). The determinant on
\(x^\perp\) up to local units is \[
 P=X^3-X^2Y+X^2Z+XY^2+XZ^2-Y^3-YZ^2+Z^3.
\] It avoids the coordinate vertices. On the edges its restrictions in
the charts \((0,1,Z),(X,0,1),(1,Y,0)\) are
\[(Z+1)(Z^2+Z-1),\quad (X+1)(X^2+1),\quad -(Y-1)(Y^2+1),\] all square-free. On the torus
with \(Z=1\), \(P_Z=0\) imposes \(Y=X-X^2\), where \(P_Y=X^3+X^2-1\) and
the remainder of \(P\) modulo this polynomial is \(-X\). The coordinate
squaring map is étale on the torus, so the sextic in the \(x_i\) is
smooth, including the edges by the simple roots there. Rank zero of the
form on \(x^\perp\) would give a singular determinant. At rank one,
completing the square exhibits a smooth double cover because the branch
is smooth. Transposition of the coefficient matrix is simultaneous
interchange of indices 2 and 3, giving the other finite projection.

By adjunction and the Koszul complex the smooth geometrically integral
surface is K3. Write \(A,B\) for the hyperplane classes:
\(A^2=B^2=2,AB=4\). Both maps are flat double covers with pushforward
\(\mathcal O\oplus\mathcal O(-3)\), by trace splitting and
\(\chi(\mathcal O)=2,H^0(\mathcal O)=k\). The first section ring is
\(S_0=k[x_1,x_2,x_3,w]/(w^2-F_6)\), with weights \(1,1,1,3\) and smooth
branch sextic. Its cone is smooth away from the vertex.

Set \(D=B-2A\). For integers \(j\) and positive integers \(q\), \[
 h^1(jA\pm qD)=(3q^2-j^2-2)_+ .
\] Indeed, the deck transformations send \(B\mapsto4A-B\) and
\(A\mapsto4B-A\), by push-pull. A positive-square class \(aA+bB\) with
\(a+b>0\) may be reflected whenever one coefficient is negative,
strictly reducing the positive integer \(a+b\) and preserving its
positive-cone component. Reduce to both coefficients nonnegative; Koszul
and Künneth give vanishing of \(H^1\) for both positive, and the double
cover pushforward gives it on the axes. Negatives use duality. For
negative square, neither sign is effective: the two isotropic rays in
this plane are nef limits of ample classes under iterates of the product
of the reflections and its inverse (trace 14, determinant one), and each
sign pairs negatively with one ray. Its \(H^1\) follows from K3
Riemann--Roch; square zero never occurs for \(jA\pm qD\). No Picard-rank
assertion is needed.

\textbf{A four-generator ideal.} Let
\(\mathcal V=\mathcal O(D)\oplus\mathcal O(A-D)\), twists measured in
\(A\). Map it to \(\mathcal O(4)^3\) by rows
\((u_1,0),(u_2,v_2),(0,v_3)\) with \(u_i\) sections of
\(4A-D=2A+(4A-B)\) and \(v_i\) sections of \(3A+D=A+B\). On each
geometric curve either system has image of dimension at least three:
both constituent finite-map polarizations give nonconstant ratios
\(r,s\), and \(1,r,s,rs\) span at least three dimensions. Consequently a
random \(k\)-section vanishes identically on such a component with
probability at most \(p^{-3}\). Choose \(u_1\ne0\), then choose
\(u_2,v_3\) avoiding its at most \(8\) components (intersect with
\(A\)), and \(v_2\) avoiding the at most \(6\) components of \(v_3\).
The minors have finite common vanishing, and the cokernel is
torsion-free of rank one by the depth lemma at closed points and local
freeness in codimension one. Taking minors and twisting gives \[
 0\longrightarrow\mathcal V(-11)\longrightarrow\mathcal O(-7)^3
 \xrightarrow{(h_1,h_2,h_3)}\mathcal I_W\longrightarrow0 .
\] The determinant is \(\mathcal O(11)\) before twisting the map to the
ideal sheaf. Riemann--Roch gives length \(68\) from \[
 (2+j^2)-3(2+(j-7)^2)+((j-11)^2-1)+((j-10)^2-1)=68 .
\] For \(j\ge11\), \(H^2(\mathcal V(j-11))=0\) by pairing the duals with
\(A\) or by negative square at zero pairing. Hence
\(H^1(\mathcal I_W(j))=0\). Lift a nowhere-zero section on \(W\) in
degree eleven (line bundles on the finite semilocal scheme are trivial)
to \(h_4\). Then \(J=(h_1,h_2,h_3,h_4)\) contains all degrees \(\ge22\):
match values on \(W\) with \(h_4\), then use \(H^1(\mathcal V(j-11))=0\)
for \(j\ge22\) to lift to the three minors. The four generators have odd
weighted degree, hence odd sign.

After flat Frobenius pullback by \(q\), \(W_q\) has length \(68q^2\). In
\(C=S_0/(h_1^q,h_2^q,h_3^q)\), the degree-\(j\) saturation kernel
\(H_j\) is \(H^1((j-11q)A+qD)\oplus H^1((j-10q)A-qD)\) by the twisted
sequence and \(H^1(\mathcal O(lA))=0\). Indeed the saturation quotient
maps to the sections on \(W_q\) and the kernel is eventually zero. Thus
\(H\) has length \(2S(q)\) and support in degrees of total width at most
\((1+2\sqrt3)q\); \(h_4^qH=0\). On \(C/H\), multiplication by \(h_4^q\)
is injective and the large-degree Hilbert function is \(68q^2\) by
eventual cohomology vanishing. The degree-\(11q\) shift telescopes,
giving \[
 \ell(S_0/J^{[q]})=11q\cdot68q^2+2S(q).
\]

\section{Isolated complete intersection and exact
transfer}\label{isolated-complete-intersection-and-exact-transfer}

Let \(R_0\) be the local ring at the cone vertex, \(\mathfrak n\) its
maximal ideal, \(y=(x_1,x_2,x_3,w)\). Since \(Q\ge22\), each variable's
\(Q\)-th power is in \(\mathfrak n J\): divide one extra positive-weight
variable in the monomial, noting \(Q\ge23\) for an odd prime power. Take
\(b_i=x_1^2,x_2^2,x_3^2,(x_1+x_2+x_3)^2\), respectively. Three common
zeros force the vertex; one or two have height at least their number, by
finiteness over the three-variable ring and dimension. Odd
\(h_i'\in h_i+\mathfrak n^{[Q]}\) can be chosen such that \[
 T=R_0[t_1,\dots,t_4]/(t_i^Q+b_i^Qt_i-h_i':1\le i\le4)
\] is smooth outside its closed point. Here is the finite-field
selection argument. Choose \(h_i'\) successively. For previously chosen
indices \(J'\) with \(|J'|\le1\), on the punctured common zero locus of
\(b_i\) and the \(b_j\) for \(j\in J'\), take the rank-\(3-|J'|\)
quotient of \(\Omega_{R_0/k}\) by the independent \(dh_j'\). At every
prime of height \(h\) on this locus we need the image of \(dh_i'\)
nonzero. Start with the list \((dh_i,dy_1,\dots,dy_4)\) in the quotient
and keep rank at least \(\min(l,3-h)\) at list length \(l\). Initially
this follows from \(h\ge1+|J'|\). To delete the last vector add
\(a_j^Q\) times it to earlier vectors, where \(a_j\) is in the maximal
ideal of \(B_0=k[x_1^2,x_2^2,x_3^2]_{(x_1^2,x_2^2,x_3^2)}\). Only points
of rank \(3-h<l\) need attention, and for each \(h\) there are finitely
many: they are generic points of the rank-\(\le3-h\) locus, by the
invariant at smaller heights. At such a point take one nonzero relation
\(v\); rank is preserved if \(v_l-\sum_{j<l}a_j^Qv_j\ne0\). Group
constraints by the contraction to \(B_0\), and process larger primes
before smaller. The extension \(R_0/B_0\) is finite (integral and the
fiber over the origin is one point), so contractions are nonmaximal.
Modify choices by a multiple in all previously processed primes and the
maximal ideal but not the current prime, obtained by multiplying
individual witnesses. At the current prime the residual domain is
infinite; in each coordinate its \(Q\)-th powers give infinitely many
different values. Proper affine constraints over the finite
residue-field extensions can all be avoided: expand in a basis over the
contracted residue field, retain one nonzero affine equation per
condition, and use the nonvanishing of their product on a product of
infinite subsets. Iterate to one vector, then integrate its added terms
\(A_jdy_j\) as \(A_jy_j\); the \(A_j\) are even \(Q\)-th powers with
zero derivative and in \(\mathfrak n^{[Q]}\). Thus every required image
is nonzero. In the Jacobian of \(T\) the rows with \(b_i\ne0\) have
their own \(dt_i\) pivots and the remaining rows are independent by
construction.

This ring is finite free of rank \(Q^4\) over \(R_0\) by monicity, local
because its closed fiber is local, and a complete intersection of
embedding dimension eight. Serre's criterion makes it a normal local
domain. Its completion satisfies the finite determinacy condition by
finite length of the Jacobian cokernel, preserved under completion. All
added equations are odd, whereas \(w^2-F_6\) is even. Writing
\(\mathfrak M=(\mathfrak n,t_i)\), we have
\(t_i^Q-h_i\in\mathfrak n JT\) (use \(b_i\in\mathfrak n^2\)), whence by
Nakayama \(\mathfrak M^{[Q]}=JT\). Therefore \[
 \ell(T/\mathfrak M^{[Qq]})=Q^4(748q^3+2S(q)).
\] For \(q=p^n\le Q\), directly killing \(y_i^q,t_i^q\) yields the
auxiliary formula \(q^4\ell(R_0/(J+\mathfrak n^{[q]}))\). Adding \(d-8\)
unused variables as odd linear equations leaves the ring and finite
determinacy unchanged, so \(a=1,t=d-4\) satisfy arithmetic realization.
This proves the exact formula in the theorem. The norm-limit module is
cyclic, killed by \(p\), and of support dimension three. It is precisely
the Galois group of the maximal unramified abelian pro-\(p\) extension
of \(K\): the base-changed layer Hilbert \(p\)-class fields are nested
and disjoint from the vertical extension over their respective layers by
total ramification. Conversely a finite unramified abelian extension
descends to a finite Galois extension with the same group by descending
defining polynomials and conjugate identities. Away from \(p\)
unramified local base change does not change inertia. At \(p\) there is
only one vertical prime, and the images of the inertia groups in the
fixed finite group decrease with intersection the inertia over the
infinite tower by compactness; thus they eventually vanish. This
identifies exactly Monsky's module, not just a proxy for layer class
groups.

\section{Asymptotics and analytic
boundary}\label{asymptotics-and-analytic-boundary}

For \(m_q=\lfloor\sqrt3 q\rfloor\) we have
\(S(q)=(2m_q+1)(3q^2-2-m_q(m_q+1)/3)\); the potentially intervening
difference \(3q^2-j^2=1\) is impossible modulo 3, and difference 2
contributes zero. With \(t=\{\sqrt3 q\}\), \(B_2(t)=t^2-t+1/6\), \[
 S(q)=4\sqrt3 q^3+\sqrt3 q(-4-2B_2(t))+\tfrac23t^3-t^2+\tfrac{13}3t-2.
\] This yields the claimed leading coefficient. A rational-coefficient
polynomial in \(p^n,n\) with such asymptotic would have degree three in
\(p^n\) and rational constant coefficient at that power, a
contradiction.

For any irrational \(\theta\) and odd \(p\ge3\), the power series with
coefficients \(B_2(\{p^r\theta\})\) has a strong natural boundary on the
unit circle. The orbit limit set \(\Omega\) of \(x\mapsto px\) is
compact and mapped onto itself. It cannot be finite: near a finite
invariant set the distance to it is eventually multiplied by \(p\) at
every step, so convergence to it would imply eventual membership and
rationality. The restricted map is not injective: otherwise its inverse
is uniformly continuous and contracts sufficiently small distances by
\(1/p\), and iterated small finite covers show \(\Omega\) is finite.
Take distinct \(x,y\) with common image. If they are sign-equivalent,
their common image is 0 or \(1/2\), a fixed point for odd \(p\); replace
\(y\) by that image to obtain a non-sign-equivalent pair. The circular
Bernoulli function separates this pair. Right limits taken at the next
time along subsequences converging to \(x,y\) consequently agree at all
nonnegative indices but differ at \(-1\). By Breuer--Simon, Theorem 1.4,
a uniform radial \(L^1\) bound on an arc implies all right limits are
reflectionless there; agreement of nonnegative coefficients then forces
agreement of negative coefficients by analytic continuation. This
contradicts the construction. After subtracting the leading term,
rescale coefficients by \(p^{-n}\); the formula exhibits a nonzero
multiple of that series, a constant sequence up to the finite shift, and
a series analytic past the unit circle. Avoiding the constant series'
singleton pole on a subarc proves the strong boundary. The normalized
error has infinitely many accumulation points since the Bernoulli
function is at most two-to-one. No eventual fixed-period polynomial
representation is possible even over \(\mathbf C\), since it would give
a rational generating function; the function is not D-finite either.

\section{Capitulation and simultaneous
realizations}\label{capitulation-and-simultaneous-realizations}

With \(N\ge3\), the realized even relation has initial form \(w^2\). For
each normalized linear form \(\ell:\Gamma/p\Gamma\to k\) with
\(\ell(\gamma_w)=1\), let \(q=p^n\) and \(U=\{qv:\ell(\bar v)=0\}\). In
\(k[\Gamma/U]\) the \(q\)-th power of that relation is \((\delta-1)^2\)
times a unit, with \(\delta=\gamma_w^q\) of order \(p\): all
\(q\)-th-powered variables are in the augmentation ideal of
\(k[q\Gamma/U]\) and \(w^q\equiv\delta-1\bmod(\delta-1)^2\). The
relative group sum \((\delta-1)^{p-1}\) vanishes in the quotient and
extension is zero. These are \(p^{d-1}\) distinct directions common to
all layers. In particular all next-standard-layer extensions vanish.
More generally an initial form of degree at most \(p-1\) gives the same
conclusion in any projection direction where it does not vanish.

For finitely many \(Q_i\) and \(R\ge md\), build the series for the
\(m\) towers in disjoint \(d\)-blocks and sum rows with the same index
(common parity). Apply finite-precision realization once in \(R\)
variables, at the maximum of the required precisions, then project to
each block. Thus one field of degree \(4pR\) supports all these
\(d\)-dimensional quotients of one vertical tower. A sufficiently small
congruence neighborhood of each projection yields precisely the same
finite precision and hence all standard layer lengths. If \(R>d\),
retain the identity on the designated block and vary the complementary
map in \(p^j\mathbf Z_p^d\), giving continuum many different kernels.
This asserts equality of lengths, not equality of the actions at
arbitrary open subgroups or realization of infinitely many different
prescribed \(Q_i\) on one base.

\section{References and scope}\label{references-and-scope}

\begin{itemize}
\tightlist
\item
  P. Monsky, \emph{p-Ranks of Class Groups in
  \(\mathbf Z_p^d\)-Extensions}, Math. Ann. 263 (1983), 509--514.
  Rationality question on p.~509.
\item
  D. Wan, \emph{Class numbers and p-ranks in \(\mathbf Z_p^d\)-towers},
  J. Number Theory, DOI \url{https://doi.org/10.1016/j.jnt.2018.11.006}. Conjecture 1.1. Its
  affirmative function-field theorem is a different case.
\item
  H. Brenner, \emph{Irrational Hilbert--Kunz multiplicities},
  arXiv:1305.5873. K3-cohomological irrationality is an input idea, not
  an originality claim here.
\item
  J. Breuer and B. Simon, \emph{Natural Boundaries and Spectral Theory},
  arXiv:1002.0823, Theorem 1.4.
\end{itemize}

AI tools used: ChatGPT

\end{document}